\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\definecolor{ink}{RGB}{26,69,101}
\definecolor{sea}{RGB}{24,101,91}
\definecolor{rust}{RGB}{155,58,35}
\definecolor{mist}{RGB}{220,240,236}
\newcommand{\dd}{\,d}
\newcommand{\RR}{\mathbb R}

\newcommand{\HH}{\mathbb H}
\newcommand{\pf}[1]{\hyperref[proof:#1]{p.\,\pageref*{proof:#1}}}
\newcommand{\markpf}[1]{\phantomsection\label{proof:#1}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,ink!85,semithick},arcplot/.style={line width=1.1pt,line cap=round,line join=round,ink}}

\newcommand{\dmu}{\,d\mu}
\newcommand{\dn}{\,d\nu}

\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\He}{\operatorname{He}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The Chen–Lawrence conjecture and the small eigenvalues of Hankel matrices}}
\title[Small eigenvalues of Hankel matrices]{The Chen--Lawrence conjecture and the small\\ eigenvalues of Hankel matrices}
\author{Eren Ercan}
\email{eren321@gmail.com}
\subjclass[2020]{Primary 47B35, 42C05; Secondary 15A18, 30H10, 41A21, 44A60}
\keywords{Hankel matrix, smallest eigenvalue, moment problem, Meixner--Pollaczek polynomials, Christoffel function, Pad\'e approximation}
\begin{document}
\begin{abstract}
We prove the Chen--Lawrence conjecture for the smallest eigenvalue of the moment matrix of $e^{-\sqrt t}\dd t$ on the positive half-line. It is asymptotic to $8\pi\sqrt{\log N}/(4\pi eN)^{2/\pi}$. For each fixed $j\ge0$, the ratio of eigenvalue $j+1$ in increasing order to the first is asymptotic to $(8\log N/\pi)^j/j!$. The alternating coefficients of the corresponding eigenvectors converge after rescaling to Hermite functions.

We prove a Szeg\H{o} theorem for measures with critical exponential decay. It gives the constants in these asymptotics, permits singular parts and yields strong asymptotics for Pad\'e approximation throughout the slit plane. The proof identifies the limiting polynomial kernel with the Hardy space kernel by a Mellin transform.
\end{abstract}
\maketitle

\section{Introduction}
Let $H_N(\mu)$ be the moment matrix of a positive measure on $[0,\infty)$,
\[
      H_N(\mu)=\left(\int t^{r+s}\dmu(t)\right)_{r,s=0}^N ,
      \qquad \lambda_{0,N}\le\cdots\le\lambda_{N,N}.
\]
For $\dmu(t)=e^{-t^\beta}\dd t$ the smallest eigenvalue stays away from zero when $0<\beta<1/2$ and decays faster than any power when $\beta>1/2$ \cite{bci,cl}. At $\beta=1/2$ the entries are the integers $2(2r+2s+1)!$. Chen and Lawrence \cite[(4.18)]{cl} predicted an algebraic decay from the trace of the inverse. Chen, Sikorowski and Zhu \cite[(3.1), (3.15)]{csz} stated the eigenvalue conjecture explicitly and tested its exponent numerically.
\begin{maintheorem}\label{cl}
For $\dmu(t)=e^{-\sqrt t}\dd t$ and each fixed integer $j\ge0$,
\begin{equation}\label{csz}
  \lambda_{j,N}\sim
  \frac{8\pi\sqrt{\log N}}{(4\pi eN)^{2/\pi}}\,
  \frac{(8\log N/\pi)^j}{j!}.
\end{equation}
\end{maintheorem}
The gap after the smallest eigenvalue explains the accuracy of the trace estimate. In fact
\[
       \lambda_{0,N}\Tr(H_N^{-1})=1+\frac{\pi}{8\log N}
                                 +o((\log N)^{-1}).
\]
The first eigenvector is concentrated on coefficients of index near $(\log N)/(2\pi)$. Each subsequent fixed eigenvector occupies the same interval of width of order $\sqrt{\log N}$. Figure~\ref{fig:modes} shows the first three shapes.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(2.1,2.13)}]
\draw[ax](-1.93,0)--(1.89,0)node[below]{$\Rea t$};
\draw[ax](0,-1.77)--(0,1.88);
\draw[ink!45,thick](0,0)circle(1.48);
\draw[arcplot] (125:1.48) arc(125:235:1.48);
\draw[sea,line width=3pt] (158:1.48) arc(158:202:1.48);
\draw[rust,line width=4pt] (172:1.48) arc(172:188:1.48);
\fill(-1.48,0)circle(2pt) node[above left=1pt]{$-1$};
\draw[ink!50,dashed](0,0)--(220:1.48)node[below left=0pt]{$t$};
\draw[->,ink](-.69,0) arc (180:220:.69);
\node[ink]at(-.92,-.36){$\theta$};
\node at(0,-2.08){$t=-e^{i\theta}$};
\end{scope}
\draw[->,thick,ink](4.05,2.12)--(5.4,2.12)node[midway,above]{$r\theta$};
\begin{scope}[shift={(5.55,2.12)},x=.43cm,y=2.22cm]
\draw[ax](-.12,0)--(10.6,0)node[below]{$y$};
\draw[ink!30](5,-.62)--(5,.75);
\foreach \x in {-4,-2,2,4}{\draw[ink!65](5+\x,.022)--(5+\x,-.022)node[below,font=\scriptsize]{$\x$};}
\draw[arcplot,domain=-5:5,samples=101]plot({\x+5},{.63162*exp(-\x*\x/4)});
\draw[arcplot,sea,dashed,domain=-5:5,samples=101]plot({\x+5},{.63162*\x*exp(-\x*\x/4)});
\draw[arcplot,rust,densely dotted,line width=1.4pt,domain=-5:5,samples=101]plot({\x+5},{.44662*(\x*\x-1)*exp(-\x*\x/4)});
\node at(5,-.935){$\textcolor{ink}{\psi_0},\ \textcolor{sea}{\psi_1},\ \textcolor{rust}{\psi_2}$};
\end{scope}
\begin{scope}[shift={(10.95,2.12)},x=.42cm,y=.73cm]
\node at(4.25,2.15){$\lambda_{j,N}/\lambda_{0,N}$};
\foreach \zz/\val/\jj/\col in {1.18/{(8aL)^2/2}/2/rust,-.15/{8aL}/1/sea,-1.48/1/0/ink}{
\draw[very thick,\col](.3,\zz)--(2,\zz)node[left=21pt,black]{$\jj$};
\node[anchor=west]at(2.45,\zz){$\val$};}
\node at(4.2,-2.84){leading terms};
\end{scope}
\end{tikzpicture}
\caption{The contribution on the coefficient circle concentrates at $-1$ on scale $1/r$. After removal of a common phase the first three modes have the shapes shown in the middle. Each extra mode costs one power of $L=\log(4N)$ because a determinant vanishes when two points of the arc meet. Here $r^2=aL/2$, with $a=1/\pi$ in Theorem~\ref{cl}.}\label{fig:modes}
\end{figure}

\subsection{The weight and the constant}
Fix $a>0$. Lift $\mu$ to the even measure $\widetilde\mu$ on $\RR$ whose image under $s\mapsto (s/a)^2$ is $\mu$. Put
\begin{equation}\label{weight}
 e^{\pi|s|}\dd\widetilde\mu(s)=h(s)\dd s+\dd\sigma(s)=\dd\nu(s),
 \qquad \sigma\perp\dd s .
\end{equation}
We assume infinite support and $\int e^{-C|s|^\delta}\dn(s)<\infty$ for some $C>0$, $0<\delta<1$. This permits factors $e^{O(t^{\delta/2})}$ in the original weight. In particular $\log^+h$ is integrable against $(1+s^2)^{-1}\dd s$ by taking out the exponential. Put
\[
  G_a=\exp\left(\frac1\pi\int_{\RR}\frac{a\log h(s)}{s^2+a^2}\dd s\right),
    \qquad L=\log(4N),\quad r=\sqrt{aL/2}.
\]
An integral of $-\infty$ gives $G_a=0$.
\begin{maintheorem}\label{spectrum}
For each fixed $j\ge0$,
\begin{equation}\label{eig}
 \lim_{N\to\infty}\frac{\lambda_{j,N}\,j!\,(4eN/a)^{2a}}
                    {8\pi a\sqrt{\pi aL}\,(8aL)^j}=G_a.
\end{equation}
If $G_a>0$, then
$\lambda_{0,N}\Tr(H_N^{-1})=1+1/(8aL)+o(L^{-1})$.
\end{maintheorem}
For $t^\alpha e^{-\pi a\sqrt t}\dd t$, $\alpha>-1$, one has
$h(s)=|s|^{2\alpha+1}/a^{2\alpha+2}$. The substitution $s=au$ followed by $u\mapsto1/u$ gives $G_a=1/a$ for every $\alpha$. This proves Theorem~\ref{cl} from Theorem~\ref{spectrum}.\markpf{cl}

\tableofcontents
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}Xr@{}}
\toprule \textbf{Subject}&\textbf{Result}&\textbf{Proof}\\ \midrule
Theorems~\ref{cl}, \ref{spectrum}&Small eigenvalues and the trace estimate&\pf{spectrum}\\
Theorem~\ref{modes}&Hermite limits of the eigenvectors&\pf{modes}\\
Theorem~\ref{kernel}&Polynomial kernel off the positive axis&\pf{kernel}\\
Theorem~\ref{pade}&Pad\'e errors on the slit plane&\pf{pade}\\
\bottomrule
\end{tabularx}
\end{center}
\subsection{The eigenvectors}
Let $\He_j$ be the monic Hermite polynomial orthogonal for the standard normal law. Put
\[
             \psi_j(y)=\frac{\He_j(y)e^{-y^2/4}}{(2\pi)^{1/4}\sqrt{j!}}.
\]
For a real unit eigenvector $v=(v_k)_{k=0}^N$ of $H_N$ at $\lambda_{j,N}$ set $V(\theta)=\sum_{k=0}^N(-1)^k v_k e^{ik\theta}$.
\Needspace{7\baselineskip}
\begin{maintheorem}\label{modes}
Suppose $G_a>0$ and $j$ is fixed. With a choice of sign for $v$, the following limits hold in $L^2(\RR)$, extending by zero outside the indicated intervals.
\begin{align}
 \frac{e^{-iry}}{\sqrt{2\pi r}} V(y/r)&\longrightarrow i^j\psi_j(y)
                                      &&(|y|\le\pi r),\label{mode}\\
 \sqrt{r/2}\,(-1)^kv_k &\longrightarrow \psi_j(x)
                    &&\left(k\le r^2+\tfrac r2 x<k+1\right).
 \label{coeffmode}
\end{align}
In the second formula the left side is a step function of $x$.
\end{maintheorem}
The same kernel that separates successive eigenvalues gives a sharp rate for rational approximation. We formulate this consequence in Section~\ref{sec:pade}. All measures in the paper satisfy the growth assumption following \eqref{weight}.

\section{A Szeg\H{o} limit for the polynomial kernel}\label{sec:kernel}
Suppose $G_a>0$. For $z$ in the upper half-plane $\HH$ define
\begin{align}
 D(z)&=(-iz/e)^{-iz}\,O_h(z), \notag\\
 O_h(z)&=\exp\left\{\frac1{2\pi i}\int_\RR
       \left(\frac1{s-z}-\frac{s}{1+s^2}\right)\log h(s)\dd s\right\} .
 \label{D}
\end{align}
The logarithm of $-iz$ is real on the positive imaginary axis. Thus $|D(s)|^2=e^{-\pi|s|}h(s)$ almost everywhere, and $D(ia)^2=(a/e)^{2a}G_a$. Let $K_N(t,u)$ be the reproducing kernel of polynomials of degree at most $N$ in $L^2(\mu)$, analytic in its first variable. Equivalently, $K_N((z/a)^2,(w/a)^2)$ is the kernel of even polynomials of degree at most $2N$ in $L^2(\widetilde\mu)$.

\begin{maintheorem}\label{kernel}
If $G_a>0$, then locally uniformly on $\HH\times\HH$,
\begin{equation}\label{klim}
 e^{iL(z-\bar w)}D(z)\overline{D(w)}
   K_N\big((z/a)^2,(w/a)^2\big)
             \ \longrightarrow\ \frac{1}{4\pi i(\bar w-z)} .
\end{equation}
\end{maintheorem}

The right side is half the reproducing kernel of $H^2(\HH)$ with Lebesgue boundary norm. The factor $1/2$ comes from reflection. After a frequency translation by $L$, one part of an even polynomial has a limit at bounded frequencies. Its reflection has the same norm and moves away by $2L$.

\subsection{Where the translation ends}
We prove the upper bound first. Set
\[
         D_2(z)=4\Gamma(2-iz)/\sqrt{2\pi},\qquad
         d\eta=|D_2|^{-2}\dd\widetilde\mu=k(s)\dd s+\dd\eta_s .
\]
Here and below $\eta_s$ denotes the singular part. Stirling's formula on the closed right half-plane shows that $D_2(z)/(-iz/e)^{-iz}$ is nonvanishing with modulus comparable to $(1+|z|)^{3/2}$. The logarithm of this modulus is the Poisson integral of its boundary values. Indeed the difference has zero boundary values and grows at most logarithmically, so odd reflection gives zero. Evenness and normalization on the imaginary axis now give $D=D_2O_k$. Also $\eta$ satisfies the growth assumption for $\nu$.

First take $\eta=k\dd s$ with $k$ bounded.
\begin{lemma}\label{remez}
If $\deg P\le2N$ and $\|P\|_{L^2(\widetilde\mu)}\le1$, then
$\|D_2P\|_{L^2(\RR)}\le\exp(o(N))$ uniformly.
\end{lemma}
\begin{proof}
Fix $A$ large and $\epsilon>0$ small. In $[-AN,AN]$ the set where $k<e^{-\epsilon N}$ has length $o(N)$. Indeed the integral of $\log^- k$ there is $o(N^2)$ by dominated convergence after division by $N^2$. Outside this set and another of length at most $e^{-\epsilon N}$ we have $|D_2P|\le e^{\epsilon N}$. Divide the interval into pieces of lengths between $\epsilon N$ and $2\epsilon N$. On each, Remez's inequality \cite{remez} bounds the supremum of $|P|$ by $e^{o(N)}$ times its supremum on the good set. In fact the factor for a missing fraction $\xi$ is $T_{2N}((1+\xi)/(1-\xi))$. For complex polynomials take a rotated real part at the maximum. The ratio of extreme moduli of $D_2$ on a piece is at most $\exp(\pi\epsilon N+O_A(\log N))$.

For $|s|\ge AN$ use the supremum of $P$ on $[-AN/2,AN/2]$ and the Chebyshev bound $(4|s|/(AN))^{2N}$. After multiplication by $D_2(s)$ the exponent is bounded by
\[
     \pi AN/4-\pi|s|/2+2N\log(4|s|/(AN))
                   +O(\epsilon N)+O_A(\log(2+|s|))+o(N).
\]
This is below $-c|s|$ for fixed large $A$. Letting $\epsilon$ decrease proves the lemma.
\end{proof}

Use the Fourier convention $f(s)=(2\pi)^{-1/2}\int e^{ist}\widehat f(t)\dd t$. The gamma integral shows that
\begin{equation}\label{lag}
 e^{iLs}D_2(s)P(s)=\frac1{\sqrt{2\pi}}\int_\RR e^{ist}
             u^2 e^{-u} Q(u)\dd t,\qquad u=4N e^{-t},
 \quad\deg Q\le2N .
\end{equation}
Indeed multiplication by $s$ acts by $i\partial_t$ inside the integral after the translation. Plancherel identifies the squared norm with $\int_0^\infty |Q(u)|^2u^3e^{-2u}\dd u$.

\begin{lemma}\label{tail}
For every $\epsilon>0$ the contribution of $t<-\epsilon$ in \eqref{lag} has $L^2$ norm $O_\epsilon(e^{-c_\epsilon N})$ and is exponentially small locally uniformly on $\HH$ under the hypotheses of Lemma~\ref{remez}.
\end{lemma}
\begin{proof}
Expand $Q$ in $L_j^{(3)}(2u)$, $0\le j\le2N$, whose squared norms are $(j+1)(j+2)(j+3)/16$ by Laguerre orthogonality \cite[\S18.3]{dlmf}. By Lemma~\ref{remez} each coefficient is $e^{o(N)}$ in modulus or smaller. In the generating function
\[
      \sum_{j\ge0}L_j^{(3)}(2u)v^j=(1-v)^{-4}e^{-2uv/(1-v)}
\]
take $|v|=q<1$. Then
\[
   e^{-u}|L_j^{(3)}(2u)|\le(1-q)^{-4}
           \exp\left(2N\log(1/q)-u\frac{1-q}{1+q}\right).
\]
For $u\ge4Ne^\epsilon$, choose $q$ sufficiently close to one to make the exponent at most $-c_\epsilon u$. This absorbs $u^2$ and the additional factor $(u/(4N))^{\Ima z}$ on compact subsets.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{kernel}]
Take even polynomials $P_N$ in the unit ball. Write $F_N(z)=e^{iLz}D(z)P_N(z)$. For each $\epsilon>0$ the functions $e^{i\epsilon z} F_N$ differ from bounded sequences in $H^2(\HH)$ by terms tending to zero in boundary norm and locally uniformly. Indeed truncate \eqref{lag} at $-\epsilon$, translate by $\epsilon$ and multiply by the bounded analytic function $O_k$. The resulting norms are at most $1+o(1)$.

Extract a weak boundary limit $F$ and a locally uniform limit. Applying the Hardy space evaluation formula for each $\epsilon$ identifies the latter with the analytic extension of $F$, whose Fourier support lies in $[0,\infty)$ by letting $\epsilon\downarrow0$. On the boundary
\[
     F_N(s)=J_N F_N(s),\qquad
     J_N f(s)=e^{2iLs}\frac{D(s)}{D(-s)} f(-s).
\]
The $J_N$ are unitary involutions and $J_N f\rightharpoonup0$ for fixed $f$ by the Riemann--Lebesgue lemma. Thus
$2\|F\|_2^2=\lim\langle F_N,F+J_N F\rangle\le\sqrt2\|F\|_2$.
At $z=x+iy$ the squared norm of evaluation on $H^2$ is $1/(4\pi y)$ by Plancherel. This gives the diagonal upper bound $1/(8\pi y)$ in \eqref{klim}.

For general $\eta$, first discard the singular part and replace $k$ by $\min(k,M)$. This increases the diagonal kernel. The outer factors converge locally uniformly by \eqref{D} as $M\to\infty$, proving the same bound.
\end{proof}

\subsection{Polynomials attaining the bound}
We construct polynomials whose two translated parts have prescribed shapes. Fix $1<\tau<1/\delta$ and let
\[
 f(z)=\int_0^\infty g(t)e^{izt}\dd t,\qquad
 g\in C_c^\infty(0,\infty),\quad
 \|g^{(j)}\|_\infty\le A^{j+1}(j!)^\tau .
\]
Such test functions are of Gevrey order $\tau$. For instance one can translate and rescale the product of $e^{-t^{-1/(\tau-1)}}$ and its reflection about $1/2$ on $(0,1)$, extended by zero. The derivative bound follows by Cauchy's estimate on circles of radius a small multiple of the distance to the nearer endpoint, then maximizing $x^{-j}e^{-c x^{-1/(\tau-1)}}$.

\begin{lemma}\label{trial}
There exist even polynomials $P_N$ of degree at most $2N$ such that locally uniformly on $\HH$,
\[
    e^{iLz}D_2(z)P_N(z)\to f(z),\qquad
    \limsup\|P_N\|_{L^2(\widetilde\mu)}^2
           \le 2\int_\RR |f|^2(k\dd s+2\dd\eta_s).
\]
\end{lemma}
\begin{proof}
Take the Meixner--Pollaczek polynomials $R_n=P_n^{(2)}(\cdot\,;\pi/2)$ from their generating function \cite[(18.23.7)]{dlmf},
\[
      \sum_{n\ge0}R_n(z)v^n=(1-iv)^{-2+iz}(1+iv)^{-2-iz}.
\]
Put
\begin{equation}\label{trialsum}
 P_N(z)=2\sqrt{2\pi}\sum_{n=2,4,\ldots,2N}
        (-1)^{n/2} n^{-2}\, g(\log(2N/n))R_n(z).
\end{equation}
Only $cN<n<c'N$ occur for some $0<c<c'<2$. The two singularities give
\[
 R_n(z)= i^n\frac{2^{-2-iz}n^{1-iz}}{\Gamma(2-iz)}
       +(-i)^n\frac{2^{-2+iz}n^{1+iz}}{\Gamma(2+iz)}
       +O(n^{|\Ima z|})
\]
on every compact set. To verify the error, expand the regular factor at each singularity, subtracting enough powers to leave a bounded remainder on the disc. The coefficient of $(1-iv)^{-\alpha}$ is $i^n\Gamma(n+\alpha)/(\Gamma(\alpha)\Gamma(n+1))$, with limiting values at exceptional parameters. The ratio estimate is uniform for bounded $\alpha$. Thus \eqref{trialsum} is a Riemann sum with step $2/n$ in the logarithmic variable. On the upper half-plane only the first term survives translation. On the real line we obtain locally uniformly
\begin{equation}\label{waves}
 D_2(s)P_N(s)=e^{-iLs}f(s)+e^{iLs}\frac{D_2(s)}{D_2(-s)}f(-s)+o(1).
\end{equation}

To control the norm on the tails, Cauchy's formula on $|v|=1-1/(n+1)$ gives
\[
             |R_n(s)|\le C(n+1)e^{\pi|s|/2}.
\]
Indeed $(1-iv)/(1+iv)$ has positive real part, and the mean of $|1+v^2|^{-2}$ is $(1-|v|^4)^{-1}$. To gain powers of $s^{-1}$, use
$2sR_n=(n+1)R_{n+1}+(n+3)R_{n-1}$. On a sum with coefficients $i^nN^{-2}b(n/N)$ supported on one parity, multiplication by $2s$ changes parity and replaces $b$, up to a constant of modulus one, by
\[
 T b(x)=Nx\{b(x+1/N)-b(x-1/N)\}+4b(x+1/N).
\]
The initial $b$ is a constant times $x^{-2}g(\log(2/x))$ on its support. It has the same Gevrey order by the chain rule (the analytic inner function has derivatives bounded by $C^{j+1}j!$ there). For $l\le c_0 N$, with $c_0$ small, the supports stay in a fixed compact subinterval of $(0,2)$. Since
\[
 \|(Tb)^{(j)}\|_\infty
       \le C\big(\|b^{(j+1)}\|_\infty+(j+1)\|b^{(j)}\|_\infty\big),
\]
induction gives $\|(T^l b)^{(j)}\|_\infty\le A_1^{j+2l+1}((j+l)!)^\tau$ with enlarged $A_1$. Taking $l$ the integer part of a small multiple of $|s|^{1/\tau}$ gives
\[
 |D_2(s)P_N(s)|\le C(1+|s|)^{3/2} e^{-c_1|s|^{1/\tau}}
\]
for $|s|\le C_1N$ and any fixed $C_1$ for large $N$. For $|s|>C_1N$ use $|v|=1/2$ in the generating function. The argument of the ratio is bounded strictly below $\pi/2$ in modulus, so the loss $2^{2N}$ is absorbed for $C_1$ large. This proves the bound everywhere.

Since $1/\tau>\delta$, we can integrate \eqref{waves} in squared modulus against $\eta$. The cross term tends to zero on the absolutely continuous part. On the singular part use $|u+v|^2\le2(|u|^2+|v|^2)$ and evenness. This gives the result.
\end{proof}

\begin{proof}[Lower bound and conclusion of Theorem~\ref{kernel}]\markpf{kernel}
Fix $z=x+iy\in\HH$. Take a nonnegative Gevrey function of integral one supported in $(0,\epsilon)$ and write $b_\epsilon$ for its transform with the convention of Lemma~\ref{trial}. Thus $|b_\epsilon(s)|\le1$ on the line, $b_\epsilon(z)\to1$ as $\epsilon\downarrow0$, and $|b_\epsilon(s)|\le C_\epsilon e^{-c_\epsilon|s|^{1/\tau}}$ by integration by parts. For any polynomial $q$ with $q(0)=1$ we may use the test
\[
      f(s)=b_\epsilon(s)\frac{z-\bar z}{s-\bar z}
                       q\left(\frac{s-z}{s-\bar z}\right).
\]
Indeed the rational factor is the transform of an integrable polynomial times a decaying exponential on $t>0$. Truncating this input at $T$ before convolution with the Gevrey function gives admissible tests. They converge in the two integrals of Lemma~\ref{trial} by domination by $C_q|b_\epsilon|$, and at $z$ as well.

Push the measure $|b_\epsilon(s)(z-\bar z)/(s-\bar z)|^2(k\dd s+2\dd\eta_s)$ to the circle under the argument of $q$. Normalized arc measure pulls back to $\dd\omega_z=y\dd s/(\pi|s-z|^2)$. The infimum of the integral of $|q|^2$ is
\[
       4\pi y\exp\int\log(|b_\epsilon|^2 k)\dd\omega_z
                  \ \le\ 4\pi y\,|O_k(z)|^2 .
\]
The circle formula follows from Jensen's inequality and the following reverse bound. For a finite measure $w\,dm+\sigma_0$ with normalized arc measure $m$, prescribe a real function $l=-\log(\min(M,\max(w,1/M)))$ off a null carrier of $\sigma_0$ and $l=-\log M$ on it. Approximate $l$ by real trigonometric polynomials in $L^1(dm+w\,dm+\dd\sigma_0)$ with the same uniform bound, using continuous approximation and Fej\'er means. For such a polynomial the exponential of $l-\int l\,dm$ is the squared modulus of an analytic exponential with constant term one. Taylor truncations approximate it in the extremal problem. Now $\limsup\int e^l(w\,dm+\dd\sigma_0)\le1$ and $-\int l\,dm\to\int\log w\,dm$, also for value $-\infty$. This proves the formula.

The evaluation gained in Lemma~\ref{trial} is $|b_\epsilon(z)|^2$, while the squared norm costs at most twice the circle infimum in the limit of the tests. Letting $\epsilon\downarrow0$ gives the desired lower bound since $D=D_2 O_k$. Local boundedness from the upper bound and Cauchy--Schwarz gives a normal family of kernels. Diagonal values determine every subsequential limit by polarization, proving \eqref{klim}.
\end{proof}
\begin{research}\label{question-1}
For $e^{-\sqrt t}\dd t$ and $j_N/\log N\to c>0$, does
$\log\lambda_{j_N,N}/\log N$ have a limit depending only on $c$? Determining that function would locate the transition from eigenvalues tending to zero to those tending to infinity.
\end{research}

\section{Small eigenvalues and eigenvectors}
Write $t_\theta=-e^{i\theta}$, $z_\theta=ia e^{i\theta/2}$, $-\pi<\theta<\pi$. On $L^2([-\pi,\pi],\dd\theta/(2\pi))$ the integral operator with kernel $K_N(t_\theta,t_\varphi)$ is $H_N^{-1}$ on the orthonormal powers $t_\theta^k$, $0\le k\le N$, and zero on their orthogonal complement. This follows by inverting the Gram matrix of the monomials. Denote its nonzero eigenvalues in decreasing order by $b_j=1/\lambda_{j,N}$.

\subsection{The vanishing determinant}
Assume $G_a>0$. For the first eigenvalue one can integrate the diagonal. To find the next one, one needs the loss when two evaluation vectors approach the same direction. For $m$ vectors that loss is a squared Vandermonde determinant.

Put $\Delta(\theta)=\prod_{l<k}(\theta_k-\theta_l)$, $d=m(m-1)/2$, and
\[
    A_N=\frac{e^{2aL}}{8\pi a D(ia)^2},
         \qquad T_N=\frac{A_N}{\sqrt{\pi aL}} .
\]
For fixed $m$ and $\theta_l,\varphi_l\to0$, Theorem~\ref{kernel} gives
\begin{align}
 &\det(K_N(t_{\theta_l},t_{\varphi_k}))_{l,k=1}^m \notag\\
 &\quad = A_N^m e^{aL\sum_l(e^{i\theta_l/2}+e^{-i\varphi_l/2}-2)}
        \,\frac{\Delta(\theta)\Delta(\varphi)}{16^d}(1+o(1)).
 \label{dlim}
\end{align}
For a relative estimate uniform down to arbitrarily small gaps, remove the exponential and divide by both Vandermondes before taking the limit. The numerator is analytic in the angles on a fixed polydisc after conjugating the second argument analytically. Successive divided differences converge locally uniformly there by Cauchy's formula. At coincidence the limiting quotient follows from the Cauchy determinant for $1/(e^{i\theta_l/2}+e^{-i\varphi_k/2})$. Each pair gives $(i/2)(-i/2)/2^2=1/16$. This also bounds the quotient uniformly on a small fixed polydisc.

Away from this arc there is a uniform saving. Every orthogonal polynomial has all zeros in $[0,\infty)$, so its modulus at $-e^{i\theta}$ decreases with $|\theta|$. Hence the diagonal on $|\theta|\ge\theta_0>0$ is $O(A_N e^{-cL})$ by \eqref{klim} at $\theta_0<\pi$. Hadamard's inequality and Cauchy--Schwarz bound the off-diagonal determinant by the square root of the product of all $2m$ diagonal entries. This controls the whole complementary region.

\begin{proof}[Proof of Theorem~\ref{spectrum}]\markpf{spectrum}
In the $m$th exterior power the kernel with respect to product measure is the determinant in \eqref{dlim} divided by $m!$, acting as zero off the alternating subspace. Apply the isometry
\[
 V(\theta)\longmapsto (2\pi r)^{-1/2} e^{-iry} V(y/r)
                   \mathbf 1_{\{|y|\le\pi r\}}
\]
in each variable, as in \eqref{mode}. The phase cancels the linear term, since $r^2=aL/2$. After division by
\[
                   S_m=T_N^m(8aL)^{-d}
\]
the kernels converge in Hilbert--Schmidt norm to
\begin{equation}\label{rank}
 \frac{\Delta(y)\Delta(v)}{m!(2\pi)^{m/2}}
            \exp\left(-\frac14\sum_l(y_l^2+v_l^2)\right).
\end{equation}
Their traces converge to the integral of its diagonal. Indeed $16r^2=8aL$, and the bounded quotient in \eqref{dlim} gives integrable Gaussian bounds times polynomials on the small arc, both for squared kernels and for the diagonal. The complementary estimate absorbs every fixed power of $L$.

The limit has rank one. Its nonzero eigenvalue is $\prod_{l=0}^{m-1}l!$ since the Vandermonde is unchanged on replacing monomials by monic Hermite polynomials. Its eigenvector is the normalized alternant of $\psi_0,\ldots,\psi_{m-1}$. Write $A_{m,N}$ for the rescaled exterior power. Its largest eigenvalue is $S_m^{-1}\prod_{l<m}b_l$. Hilbert--Schmidt convergence gives operator norm convergence. Since the limit is positive of rank one, the norm and trace therefore have the same positive limit. In particular
\[
       \prod_{l<m} b_l \ \sim\
       \sum_{j_1<\cdots<j_m} b_{j_1}\cdots b_{j_m}
                 \ \sim\ S_m\prod_{l<m}l! .
\]
Dividing consecutive formulas gives $b_j\sim T_N j!/(8aL)^j$, as required. At $m=2$ this also gives
\[
 0\le b_0\sum_{k\ge2}b_k\le
       \sum_{i<j} b_i b_j-b_0b_1=o(b_0b_1).
\]
Thus the tail beyond $b_1$ is $o(b_1)$, as required for the trace. If $G_a=0$, add $\epsilon e^{-\pi|s|}\dd s$ to the lift. Every eigenvalue increases by the min--max principle. Let $\epsilon\downarrow0$ in the upper bound, using $\int\log(h+\epsilon)\dd\omega_{ia}\downarrow-\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{modes}]\markpf{modes}
Norm convergence to \eqref{rank} gives convergence of the top exterior eigenvector up to phase. This determines the projection onto the first $m$ transformed eigenvectors. Indeed the matrix element of this projection at $f,f$ is the squared norm of contraction of the unit exterior vector by $f$. Subtracting consecutive projections gives convergence of each one-dimensional eigenspace. Real coefficients imply that the transformed functions at $-y$ and $y$ are conjugates. This fixes the phase of the limiting $\psi_j$ up to a sign as $i^j$, proving \eqref{mode}.

With the unitary Fourier transform of Section~\ref{sec:kernel}, the inverse transform of the step function in \eqref{coeffmode} is
\[
    \frac1{\sqrt{\pi r}} e^{-2irv} V(2v/r)
                         \int_0^1 e^{2iuv/r}\dd u .
\]
By \eqref{mode} this converges on bounded intervals in $L^2$ to $\sqrt2\,i^j\psi_j(2v)$, the inverse transform of $\psi_j$ by the Hermite generating function. Both the step functions and the limit have norm one. Thus convergence holds on the whole line.
\end{proof}

\section{Pad\'e approximation}\label{sec:pade}
Let $F(w)=\int(t+w)^{-1}\dmu(t)$ for $w\notin(-\infty,0]$. Let $R_N$ have numerator degree at most $N-1$ and denominator degree at most $N$, matching the first $2N$ terms of $F$ at infinity. Write $w=u^2$ with $\Rea u>0$.

\begin{maintheorem}\label{pade}
If $G_a>0$, locally uniformly for $\Rea u>0$,
\[
       (4N)^{2au}\big(F(u^2)-R_N(u^2)\big)
                    \ \longrightarrow\ \frac{2\pi a}{u}\,D(iau)^2 .
\]
In particular for $t^\alpha e^{-\pi a\sqrt t}\dd t$ with $\alpha>-1$ the error is asymptotic to $2\pi u^{2\alpha}(au/(4eN))^{2au}$.
\end{maintheorem}
\begin{proof}\markpf{pade}
Let $p_N$ be the monic orthogonal polynomial for $\mu$ and $p=p_N/p_N(-u^2)$. Polynomial division and orthogonality give
\[
      F(u^2)-R_N(u^2)=\int\frac{p(t)}{t+u^2}\dmu(t)
                            =\int\frac{p(t)^2}{t+u^2}\dmu(t).
\]
Indeed subtracting the first integral from $F$ gives the stated rational type, and the last integral is $O(w^{-2N-1})$ on the positive axis. For $u>0$ it minimizes $\int |q|^2\dd\mu/(t+u^2)$ subject to $\deg q\le N$, $q(-u^2)=1$, since $q-p$ contains the factor $t+u^2$. Its value is the reciprocal diagonal kernel for this measure. The new outer factor in \eqref{D} multiplies $D(z)$ by $a/(au-iz)$, which at $iau$ equals $1/(2u)$. Equation \eqref{klim} proves the result on the real radius.

For $u$ on a compact subset of the right half-plane, the form with density $\Rea(u/(t+u^2))$ is uniformly comparable to the one with density $1/(1+t)$. Write $\|\cdot\|_*$ for the latter norm. Orthogonality gives
\[
     \int \frac{u|p|^2}{t+u^2}\dmu
                =\int\frac{u\bar p q}{t+u^2}\dmu
\]
for every such $q$, since $\bar p$ on the ray is a scalar multiple of $p_N$ and $(q-p)/(t+u^2)$ is a polynomial of degree below $N$. Thus $\|p\|_*\le C\|q\|_*$. Minimizing the right side and using \eqref{klim} for $\dd\mu/(1+t)$ gives local boundedness after scaling. Analytic continuation by normal families proves the limit. For the stated weights $O_h(iau)^2=u^{2\alpha+1}/a$, first for real positive $u$ by the Poisson integral, then by analyticity.
\end{proof}

\begin{research}\label{question-2}
For $e^{-\sqrt t}\dd t$, what is the first correction to \eqref{csz} at each fixed $j$? In particular, does the relative error in \eqref{csz} multiplied by $\log N$ have a finite limit? The trace comparison accounts for one term at this scale. The approximation of the kernel also enters.
\end{research}

\par\Needspace{7\baselineskip}

\end{document}